\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,microtype}
\usepackage[left=25mm,right=25mm,top=25mm,bottom=26mm,headheight=14pt,headsep=7mm]{geometry}
\usepackage{fancyhdr}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array,enumitem,needspace,xurl}
\usepackage{xcolor}
\definecolor{linkblue}{RGB}{24,65,132}
\usepackage[colorlinks=true,linkcolor=linkblue,citecolor=linkblue,urlcolor=linkblue,filecolor=linkblue]{hyperref}
\hypersetup{pdftitle={Investigating the weakly group-theoretical problem for fusion categories},
pdfauthor={Sebastian Burciu, Jingcheng Dong, S\'ebastien Palcoux},bookmarksdepth=3,bookmarksopen=true,bookmarksopenlevel=1,bookmarksnumbered=true}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\C}{\mathcal C}

\newcommand{\one}{\mathbf1}
\renewcommand{\Vec}{\mathrm{Vec}}
\newcommand{\FPdim}{\operatorname{FPdim}}
\newcommand{\Irr}{\operatorname{Irr}}
\newcommand{\cond}{\operatorname{cond}}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\lcm}{\operatorname{lcm}}
\newcommand{\FSexp}{\operatorname{FSexp}}
\newcommand{\QQ}{\mathbb Q}
\newcommand{\CC}{\mathbb C}
\newcommand{\ZZ}{\mathbb Z}
\newcommand{\F}{\mathbb F}
\newcommand{\Z}{\mathcal Z}
\newcommand{\repo}{https://github.com/sebastienpalcoux/WGT-fusion-categories}
\newcommand{\proofsnapshot}{80ed3bcd05a8501496ecc7e761b58ee93965c923}
\providecommand{\WGTpath}{\repo/blob/\proofsnapshot/papers/}
\newcommand{\sourcepdf}[2]{\href{\WGTpath#1}{#2}}
\newcommand{\paperpage}[3]{%
  \href[page=#2]{\WGTpath\csname sourcefile#1\endcsname}{#3}}
\newcommand{\projectcite}[3]{%
  \paperpage{#1}{#2}{[\csname sourcelabel#1\endcsname, #3]}}
\newcommand{\newproofhref}[2]{\sourcepdf{#1}{#2}}
\newcommand{\newsourcecite}[1]{\paperpage{#1}{1}{[\csname sourcelabel#1\endcsname]}}
\newcommand{\sourcefileOrder}{appendices/Formal-codegrees.pdf}

\newcommand{\sourcefileLocal}{research-drafts/local-restrictions/Local-extensions.pdf}
\newcommand{\sourcefileCodegree}{rank-bounds/codegree36/Codegree-36.pdf}

\newcommand{\sourcefileNewDimension}{research-drafts/dimension-324000/Dimension.pdf}
\newcommand{\sourcefileNewRank}{rank-bounds/rank100/Rank-100.pdf}

\newcommand{\companionhref}[2]{\sourcepdf{#1}{#2}}

\newcommand{\perfectfile}[2]{\companionhref{rank-bounds/perfect77/#1}{#2}}
\newcommand{\sourcefileFamilies}{research-drafts/dimension-families/Families.pdf}
\newcommand{\sourcefilePerfect}{rank-bounds/perfect77/Perfect.pdf}

\newcommand{\sourcefileCharacters}{research-drafts/character-rings/CharacterRings.pdf}

\newcommand{\sourcefileDimension}{Below_5400_squared.pdf}
\newcommand{\sourcefileThreePrime}{three-prime-dimensions/three_prime_dimensions.pdf}
\newcommand{\sourcefileRank}{rank-bounds/full/Rank-modular-data.pdf}
\newcommand{\sourcefileFrontier}{research-drafts/p6q6r4/p6q6r4_manuscript.pdf}

\title{\textbf{Investigating the weakly group-theoretical problem}\\[3pt]\textbf{for fusion categories}}
\author{Sebastian Burciu \and Jingcheng Dong \and S\'ebastien Palcoux}
\date{2 January 2027}
\begin{document}
\maketitle
\begin{center}
\footnotesize Research draft prepared with AI assistance. Independent human verification is pending.
\end{center}

\begin{abstract}
We survey dimension and rank bounds for weakly integral fusion categories.
Any such category that is not weakly group-theoretical has
Frobenius--Perron dimension \(D\ge352\,800\). If the category is braided,
then \(D\ge14\cdot88\,200^2=108\,909\,360\,000\).
We also discuss the cube-free theorem for braided fusion categories
and the result for dimensions dividing \(p^a q^b r^4\),
with distinct primes in any order and \(a,b\) arbitrary nonnegative integers.
A non-pointed simple integral modular category would have rank at least
\(100\). Through rank \(77\) there are exactly \(298\) nontrivial perfect
weakly integral modular categories up to braided equivalence. All are
weakly group-theoretical and \(54\) fail to be group-theoretical.
\end{abstract}

\section{Two questions about size}\label{sec:intro}

Etingof, Nikshych and Ostrik asked whether every weakly integral fusion
category is weakly group-theoretical \cite[Section~11, Question~2]{ENO}.
For a fusion category \(\C\) over \(\CC\), choose one representative
of each simple isomorphism class and write \(d_X=\FPdim(X)\). We measure
the size of \(\C\) by
\[
 D=\FPdim(\C)=\sum_{X\in\Irr(\C)}d_X^2,\qquad
 r=|\Irr(\C)|.
\]
Here \(D\) is the \emph{dimension} and \(r\) the \emph{rank}. The
category is \emph{weakly integral} when \(D\) is an integer and
\emph{integral} when every \(d_X\) is an integer. It is \emph{pointed}
when every \(d_X=1\).

A category is \emph{weakly group-theoretical} (WGT) if it is categorically
Morita equivalent to a nilpotent fusion category. Replacing
\emph{nilpotent} by \emph{pointed} gives the definition of
\emph{group-theoretical}. We use solvability in the sense of \cite{ENO}
and the conventions of \cite{EGNO}.

The second question is whether a non-pointed simple integral modular
category exists. A positive answer is equivalent to the existence of a
simple integral fusion category outside the WGT class
\cite[Theorem~5.8]{LPR}. Here \emph{simple} means that the only fusion
subcategories are \(\Vec\) and \(\C\). A modular category has trivial
M\"uger center.

A non-pointed simple category is \emph{perfect}, meaning that its only
invertible simple object is the unit. Among integral modular categories the converse
fails already in rank \(22\). We will see how these examples arise
and why the bound for simple categories helps classify perfect ones.

Sections~\ref{sec:dimensions} and~\ref{sec:ranks} survey the bounds and
examples. Sections~\ref{sec:arithmetic} and~\ref{sec:decomposition} describe
what characters and prime divisors tell us about the category.
Section~\ref{sec:codegrees} states the norm bound and its consequences.
The proofs are in \newsourcecite{Order}.

\clearpage
\section{Dimension bounds and infinite families}\label{sec:dimensions}

\subsection{Uniform bounds}

Call a braided counterexample \emph{minimal} if no braided
counterexample has dimension properly dividing its dimension.
In a minimal counterexample every prime occurs at least twice
\projectcite{Families}{1}{Lemma~1.1}.
This explains the role of the largest square-full divisor
\[
 Q(D)=\prod_{v_p(D)\ge2}p^{v_p(D)} .
\]
For example, \(Q(2^3\cdot3^2\cdot5)=2^3\cdot3^2\).
Multiplying \(D\) by a coprime square-free integer leaves \(Q(D)\)
unchanged. We use the two thresholds
\[
 A=14\cdot88\,200^2=108\,909\,360\,000,\qquad
 H=352\,800,\qquad H^2=124\,467\,840\,000 .
\]

\begin{theorem}[{\projectcite{NewDimension}{1}{Theorem~A, Corollary~B and \S59}}]\label{thm:dimension}
Let \(\C\) be a weakly integral fusion category of dimension \(D\).
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2em,itemsep=2pt,topsep=3pt]
\item If \(\C\) is braided and \(Q(D)<A\), then \(\C\) is WGT.
\item If \(\C\) is braided and \(Q(D)=n^2\) with \(n<H\), then
\(\C\) is WGT.
\item Without any braiding assumption, \(\C\) is WGT if \(D<H\).
\end{enumerate}
\end{theorem}

\paragraph{Why the square case matters.}
The second bound applies whenever \(Q(D)\) is a square, even if \(D\)
itself is nonsquare. Its most important application is to the Drinfeld
center. For every fusion category \(\C\) of dimension \(D\),
\[
       \FPdim\Z(\C)=D^2,\qquad
       \C\text{ is WGT}\ \Longleftrightarrow\ \Z(\C)\text{ is WGT}
       \quad\text{\cite[Proposition~4.1]{ENO}} .
\]
Thus the stronger square bound gives the general threshold in~(iii).
In particular a non-pointed simple integral fusion category of dimension
below \(H\) is tensor equivalent to \(\operatorname{Rep}(G)\) for some
nonabelian finite simple group \(G\) \cite[Proposition~9.11]{ENO}.
\S\ref{sec:recognition} addresses recognition of a specified group.

\subsection{Cube-free dimensions}

With no restriction on the number of primes, Azzouz, Burciu, Dong
and Palcoux \cite[Theorem~1.1]{Cube} prove that every braided fusion
category of cube-free dimension is WGT. It is solvable exactly when
its M\"uger center is solvable. In particular this holds in both the
nondegenerate and the slightly degenerate cases.

For square-free \(n\), applying this theorem to the center in dimension
\(n^2\) gives solvability for \emph{every} fusion category of dimension
\(n\). Integral ones are group-theoretical. A simple one with \(n>1\)
is pointed of prime dimension \cite[Corollaries~1.2--1.3]{Cube}.

Theorem~\ref{thm:dimension} allows high powers of small primes. The
cube-free theorem allows arbitrarily many repeated primes of
arbitrarily large size. For squares of square-free integers this leads
to an exact criterion for the existence of a prime integral modular
category (\S\ref{sec:signed}).

\clearpage
\subsection{Two unrestricted exponents}\label{sec:families}

Call a prime \emph{repeated} in \(D\) if its exponent is at least two.
Dong \cite[Theorem~3.1]{Dong} proved weak group-theoreticity for braided
categories with at most two repeated primes. How large can the exponent
of a third prime be if the first two exponents are unrestricted?

Write \(\mathcal W(N)\) if every weakly integral braided fusion
category with \(Q(D)\mid N\) is WGT. In particular one can lower
any displayed exponent and adjoin arbitrary coprime square-free
factors. Within each formula primes are distinct and \(a,b,j\)
are arbitrary nonnegative integers.

\begin{theorem}[{\projectcite{Families}{2}{Proposition~2.1}}]\label{thm:quartic}
For every ordering of \(p,q,r\) one has \(\mathcal W(p^a q^b r^4)\).
\end{theorem}

This settles the entire family \(p^6q^6r^4\) studied in
\newsourcecite{ThreePrime} and \newsourcecite{Frontier}. It covers both the
earlier endpoint \(5\,400^2\) of \newsourcecite{Dimension} and
\(5^6\cdot7^6\cdot23^4=22\,680\,875^2\). In odd dimension the conclusion
strengthens to solvability \cite[Proposition~7.1]{NP}.

Table~\ref{tab:families} gives further families with two unrestricted
exponents. In particular, its first row allows \(2^a3^b5^5\) for all \(a,b\).

\begin{table}[!ht]
\centering\small
\caption{Further products \(N\) satisfying \(\mathcal W(N)\) for all \(a,b\ge0\).
Here \(S=\{3,5,7,13,17\}\).}
\label{tab:families}
\renewcommand{\arraystretch}{1.16}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lll@{}}
\toprule
\(N\) & Sufficient conditions & Reference\\
\midrule
\(p^a q^b r^5\) & \(r<\min(p,q)\) or \(r\in\{3,5,7\}\) & \projectcite{Families}{3}{Prop.~2.3}\\
\(2^h p^a q^b\) & \(2<p<q\), \(h=6\) if \(q=5\), \(7\) if \(q=7\), \(9\) if \(q\ge11\) & \projectcite{Families}{3}{Prop.~2.4}\\
\midrule
\(p^a q^b (rs)^3\) & \(r<s<p<q\) & \projectcite{Families}{9}{Thm.~6.1}\\
\(2^a 3^b 5^3 7^3\) & No further restriction & \projectcite{Families}{5}{Cor.~3.2}\\
\(2^5 r^3 p^a q^b\) & \(p,q,r\) odd & \projectcite{Families}{5}{Cor.~3.2}\\
\(p^a q^b r^3 s^4\) & All primes odd, \(r\in S\) or \((r=11\text{ and }s\in\{3,5,7\})\) & \projectcite{Families}{5}{Prop.~3.3}\\
\midrule
\(p^a q^b r^2(st)^3\) & All primes odd, \(s,t\in S\) & \projectcite{Families}{5}{Prop.~3.3}\\
\bottomrule
\end{tabular*}
\end{table}

In the last row take \(s=3,\ t=5\) and odd \(p,q,r\notin S\).
One can also multiply \(N\) by \(2^3(7\cdot13\cdot17)^2\), giving
nine repeated primes when \(a,b\ge2\) \projectcite{Families}{5}{\S3.3}.

\paragraph{Without a braiding.}
Applying Theorem~\ref{thm:quartic} to the center gives WGT for every
fusion category of dimension dividing \(p^a q^b r^2\)
\projectcite{Families}{8}{Corollary~5.1}. For \(r<s<p<q\), every
fusion category of dimension dividing \(rsp^a q^b\) is solvable
\projectcite{Families}{9}{Theorem~6.1}.

\subsection{Varying the prime and its exponent}

Fix \(m\ge1\). To prove WGT in all braided dimensions \(p^j t\) with
\(t\mid m\), \(p\nmid m\) and \(j\ge0\), it suffices to check the divisors
of \(m\) and finitely many further dimensions, even as \(p\) varies
\projectcite{Families}{10}{Theorem~7.1}.

If \(\mathcal W(B)\) holds, then \(\mathcal W(Bp^j)\) holds for
every \(j\ge0\) once \(p\) exceeds an effective bound depending only
on \(B\) \projectcite{NewDimension}{492}{Corollary~38.46}.
For \(B=324\,000^2\), the following sufficient conditions illustrate
how much the bound drops when the exponent is fixed at two
\projectcite{Families}{7}{Proposition~4.1}.
\[
 \mathcal W(Bp^j)\quad(p>46\,785,\ j\ge0),\qquad
 \mathcal W(Bp^2)\quad(p\ge67).
\]
The second bound implies that every fusion category of dimension
dividing \(324\,000p\) is WGT for every prime \(p\ge67\).

\clearpage
\section{Rank bounds and classification}\label{sec:ranks}

\subsection{Non-pointed simple integral modular categories}

\begin{theorem}[{\projectcite{NewDimension}{1}{Corollary~B}, \projectcite{NewRank}{1}{Theorem~A},
\projectcite{Rank}{1}{Corollary~B}}]\label{thm:rank}
A non-pointed simple integral modular category has dimension
\(D\ge A\), and \(D\ge H^2\) when \(D\) is a square. Its rank satisfies
\[
\begin{array}{@{}lrr@{}}
\toprule
& D\text{ square}&D\text{ nonsquare}\\
\midrule
D\text{ even}&\ge100&\ge100\\
D\text{ odd}&\ge217&\ge219\\
\bottomrule
\end{array}
\]
\end{theorem}

A non-pointed integral braided WGT category contains a nontrivial
Tannakian subcategory \cite[Theorem~3.1]{Natale}. In a simple modular
category this is impossible. The dimension bounds therefore come
from Theorem~\ref{thm:dimension}. The odd-dimensional rank bounds
come from \projectcite{Rank}{1}{Corollary~B}, independently of the
general bound in \newsourcecite{NewRank}.

\paragraph{How arithmetic constrains rank.}
Write \(D=qM^2\) with \(q\) square-free. Since the formal codegrees
\(D/d_X^2\) are integers, the dimension formula takes the form
\[
             \sum_{X\in\Irr(\C)}\frac{1}{b_X^2}=q,\qquad
             b_X=M/d_X\in\ZZ_{>0}.
\]
The rank counts the terms. The twists constrain which denominators can
occur together and with what multiplicities. In the even square case
these restrictions lead to a finite enumeration
\projectcite{NewRank}{292}{Theorem~36.2}.

A single twist can also force large rank, even without simplicity.
In any integral modular category of dimension divisible by eight, if
the twist of an odd-degree simple has order divisible by an odd integer
\(m>0\), then
\[
                         r\ge 8m
             \qquad\text{\projectcite{Local}{123}{Corollary~24.14}}.
\]

\subsection{Perfect categories below rank 100}

The Drinfeld center of \(A_5\)-graded vector spaces is perfect of rank
\(22\). It contains \(\operatorname{Rep}(A_5)\), supported at the
identity, as a proper fusion subcategory. This is why the example
is compatible with Theorem~\ref{thm:rank}.

Every nontrivial perfect weakly integral modular category of rank
below \(100\) is integral and has a unique minimal nontrivial fusion
subcategory \(\operatorname{Rep}(G)\) for a nonabelian finite simple
group \(G\) \projectcite{Perfect}{3}{Theorem~2.1}. Indeed,
Theorem~\ref{thm:rank} forces any minimal nontrivial subcategory to
be symmetric. Two distinct ones would centralize each other, and
their product would force rank at least \(5\cdot20=100\).
The classification through rank \(77\) uses this uniqueness.

A restriction on the formal codegrees survives in every rank.
In a nontrivial perfect integral modular category no formal codegree
is square-free \projectcite{Rank}{20}{Theorem~5.1}.

\clearpage
\subsection{Classification through rank 77}\label{sec:perfect}

\begin{theorem}[{\projectcite{Perfect}{1}{Theorem~1.1}}]\label{thm:perfect}
Up to braided equivalence there are exactly \(298\) nontrivial
perfect weakly integral modular categories of rank at most \(77\).
All are integral and WGT. Exactly \(244\) are group-theoretical.
Table~\ref{tab:perfect} gives the complete list.
\end{theorem}

\begin{table}[h!]
\centering
\caption{Perfect categories through rank \(77\), excluding \(\Vec\). Here \(L_j(q)=\mathrm{PSL}_j(q)\).}
\label{tab:perfect}
\renewcommand{\arraystretch}{1.18}
\begin{tabular*}{.93\linewidth}{@{\extracolsep{\fill}}rllrr@{}}
\toprule
Rank & \(G\) & Construction & Dimension & Classes\\
\midrule
22 & \(A_5\) & Twisted double & \(60^2\) &18\\
32 & \(L_2(7)\) & Twisted double & \(168^2\) &12\\
37 & \(A_5\) & Semion centralizer & \(2\cdot60^2\) &36\\
44 & \(A_6\) & Twisted double & \(360^2\) &24\\
44 & \(A_5\) & Gauging of \(\mathcal P\) & \(16\cdot60^2\) &18\\
57 & \(L_2(7)\) & Semion centralizer & \(2\cdot168^2\) &24\\
58 & \(L_2(11)\) & Twisted double & \(660^2\) &30\\
68 & \(L_2(8)\) & Twisted double & \(504^2\) &23\\
74 & \(A_5\) & Gauging of \(\mathcal P\boxtimes\mathcal S_\pm\) & \(32\cdot60^2\) &36\\
74 & \(L_2(8)\) & Twisted double & \(504^2\) &23\\
74 & \(L_2(13)\) & Twisted double & \(1092^2\) &42\\
74 & \(A_7\) & Twisted double & \(2520^2\) &12\\
\midrule
\multicolumn{4}{l}{Nontrivial braided equivalence classes}&298\\
\bottomrule
\end{tabular*}

\smallskip
\begin{minipage}{.93\linewidth}\small
Here \(\mathcal P\) is the pointed modular category on the even-weight
vectors of \(\F_2^5\) with twist \((-1)^{|v|/2}\), where \(|v|\) is
Hamming weight. The group \(A_5\) permutes the coordinates.
The semions \(\mathcal S_\pm\) have nonunit twists \(\pm i\).
\end{minipage}
\end{table}

\paragraph{The intrinsic group.}
For every nontrivial perfect weakly integral modular category of
rank below \(100\), let \(\mathcal E\simeq\operatorname{Rep}(G)\)
be its unique minimal nontrivial fusion subcategory.
Its M\"uger centralizer \(\mathcal E'\) is the unique maximal proper
fusion subcategory. Every simple outside \(\mathcal E'\) generates
\(\C\), and \(\C\) is prime for braided Deligne decomposition
\projectcite{Perfect}{3}{Theorem~2.1}.

\paragraph{Which categories are group-theoretical?}
The \(184\) twisted doubles and \(60\) semion centralizers are
group-theoretical. The doubles are centers of categories of \(G\)-graded
vector spaces with possibly nontrivial associator.
The centralizers arise from twisted doubles of
\(\mathrm{SL}_2(q)\), for \(q=5,7\), by taking the centralizer of a
semion subcategory \projectcite{Perfect}{19}{Theorem~9.1}.
The rank-\(37\) examples of dimension \(7\,200\) correct the assertion
on \projectcite{Core}{114}{p.~114} after Proposition~17.2 that only the \(A_5\)
doubles occur below dimension \(14\,400\).

The remaining \(54\) classes are faithful \(A_5\)-gaugings and fail
to be group-theoretical. The first such classes have rank \(44\).
At rank \(74\) the two semion signs distinguish braided classes even
though they give the same multiset of simple dimensions
\projectcite{Perfect}{74}{Corollary~A.1}.

\clearpage
\section{Characters, blocks and formal codegrees}\label{sec:arithmetic}

The bounds in Sections~\ref{sec:dimensions} and~\ref{sec:ranks} have a
common source. Congruences between characters force relations between
twists. Some of these relations hold in every weakly integral modular
category and admit applications far from the original bounds.

\paragraph{Orthogonality on a block.}\label{par:block}
Let \(\C\) be a weakly integral modular category with its positive
spherical structure. Let \(S\) be the modular matrix
with \(S_{\one X}=d_X\), put \(s=S/\sqrt D\), and denote the twist
of \(X\) by \(\theta_X\). The columns of \(s\) are orthonormal. To
what extent does this survive restriction to a subset of the rows?

Fix a prime above \(p\) in a common number field for the characters.
Two labels \(Z,Z'\) lie in the same \emph{full \(p\)-block} if their
characters
\[
                   \chi_Z(X)=S_{XZ}/d_Z
\]
agree modulo that prime for every \(X\).
Write \(\theta_{X,p}\) for the \(p\)-primary part of the twist.
For each full \(p\)-block \(B\),
\[
       \theta_{X,p}\ne\theta_{Y,p}\quad\Longrightarrow\quad
       \sum_{Z\in B}\overline{s_{ZX}}s_{ZY}=0
       \qquad\text{\projectcite{Frontier}{23}{Theorem~3.2}} .
\]
Thus columns with distinct primary twists are orthogonal on
\emph{every} block separately. For instance, when \(p\nmid D/d_Z^2\)
the block of \(Z\) is a singleton, and \(S_{ZY}=0\) whenever \(p\)
divides the order of \(\theta_Y\).

The proof rotates tensor factors with an insertion from the center
\projectcite{Frontier}{22}{Lemma~3.1}. Shen \cite[Proposition~7.4]{Shen}
adapts the argument of \projectcite{Core}{12}{Lemma~3.1 and Theorem~3.2}
to Drinfeld centers without weak integrality. There a single Galois
conjugate \(G\) of the unit suffices. One groups the labels by the
residue of \(\chi_Z(G)\) alone.

\paragraph{A modular matrix in characteristic \(p\).}
For an arbitrary modular category use categorical dimensions and
reduce at a prime above \(p\). The blocks of \emph{maximum defect}
are those containing a simple of nonzero reduced dimension.
The reduction of \(S\) factors through a symmetric matrix indexed
by these blocks \projectcite{Local}{114}{Theorem~24.1}.
There is a corresponding algebra over \(\overline{\F}_p\). It is the
quotient of the fusion algebra by the common kernel of the residue
characters of maximum defect. It has a basis indexed by the same
blocks, and the smaller matrix gives its structure constants by
a Verlinde formula.

\paragraph{A constraint on double braiding.}
A minimal braided counterexample is integral. It is either simple
and modular, or slightly degenerate with M\"uger center the category
of super vector spaces. In the latter case it is the even component
of an integral modular extension
\projectcite{NewDimension}{6}{Proposition~2.1 and Lemma~2.2}.

Let \(X,Y\) be noninvertible simples of the minimal counterexample.
The braiding defines an endomorphism of \(X\otimes Y\),
\[
                        M_{X,Y}=c_{Y,X}c_{X,Y}.
\]
If this endomorphism has exactly two eigenvalues, their quotient
has order at most six \projectcite{NewDimension}{52}{Theorem~12.1}.
This bound is independent of the number of prime divisors of \(D\).

\clearpage
\subsection{Character fields and twist orders}\label{sec:field}

Let \(E\) be an irreducible representation of a fusion ring \(R\) over
\(\CC\). Write \(K_E=\QQ(\chi_E(X):X)\) for its character field. Its
formal codegree \(f_E\) is the Schur element for the coefficient of the
unit, so that \((\dim E)f_E=\sum_X|\chi_E(X)|^2\).
The different \(\mathfrak D_{K_E/\QQ}\) is the inverse of the trace dual
of \(\mathcal O_{K_E}\).

\begin{theorem}[The different and a rational codegree,
{\projectcite{Frontier}{14}{Theorem~2.7 and Corollary~2.8}}]\label{thm:different}
Suppose \(R\) is categorifiable over \(\CC\) or has cyclotomic character
values. If \(f_E\) is rational, then it is a positive integer and
\[
 \mathfrak D_{K_E/\QQ}\mid f_E\mathcal O_{K_E},
 \qquad \cond(K_E)\mid 2f_E.
\]
In particular every prime ramifying in \(K_E\) divides \(f_E\).
\end{theorem}

Here \(\cond(K)\) is the least \(n\) with \(K\subseteq\QQ(\zeta_n)\).
For symmetric integral character data one has the sharper bound
\(\cond(K_X)\mid f_X\)
\projectcite{Frontier}{15}{Theorem~2.9}. This applies to the ordinary
integral modular table and to the positive reduced table of an
integral slightly degenerate category. The next section removes the
rationality assumption for the divisibility by the different.

\paragraph{Individual and relative twist orders.}\label{par:twist}
For a weakly integral modular category use the positive spherical
structure. Let \(T=\operatorname{diag}(\theta_X)\) and put
\(m_X=\ord(\theta_X)\), \(N=\ord(T)\) and
\(f_X=D/d_X^2\in\ZZ\). By \projectcite{Frontier}{42}{Theorem~3.35},
\[
 (m_X)_{\rm odd}\mid f_X,\quad
 m_X\mid\begin{cases}4f_X&\text{in the integral case},\\
                       8f_X&\text{in general},\end{cases}
 \quad \ord(\theta_X/\theta_Y)\mid4\lcm(f_X,f_Y),\quad N\mid4D .
\]
In the integral slightly degenerate case the odd part divides the
reduced codegree \((D/2)/d_X^2\). Passing to the center gives
\(\FSexp(\C)\mid4n^2\) and \(\FSexp(\C)_{\rm odd}\mid n^2\)
for every weakly integral fusion category of dimension \(n\).

\paragraph{An application to Hopf algebras.}
Kashina, Oseledets and Sommerh\"auser
\cite[Proposition~7.2 and Lemma~8.3]{KOS} discuss the Galois
averaging and parity arguments of
\projectcite{Core}{7}{Lemma~2.4} and
\projectcite{Core}{9}{Theorem~2.9}.
For a complex semisimple Hopf algebra \(H_0\) of dimension \(n\)
they obtain
\[
                              \exp H_0\mid n^2
\]
by combining the individual twist bound for simples of the double
with a bound of Etingof and Gelaki \cite[p.~3]{KOS}.

\paragraph{Rigidity at equality.}
In a full \(p\)-block \(B\) of an integral modular category with
positive spherical structure take \(p\) odd and set
\[
 b=\min_{X\in B}v_p(d_X),\qquad e=v_p(D)-2b .
\]
If \(e\ge2\), some character in \(B\) has field conductor with
\(p\)-part \(p^e\) if and only if some twist in \(B\) has order
with \(p\)-part \(p^e\). In this event every label has height zero,
meaning \(v_p(d_X)=b\) throughout \(B\), and there are just two
possible sizes
\[
                  |B|=p^e\qquad\text{or}\qquad |B|=(p^e+3)/2
                  \qquad\text{\projectcite{Local}{128}{Theorem~24.23}} .
\]

\clearpage
\subsection{The different and norms of formal codegrees}\label{sec:codegrees}

If a prime divides the norm of a formal codegree \(f\), how large
must its exponent be? Meng, Schopieray and Yu conjectured the lower
bound \(\tfrac12[\QQ(f):\QQ]\) \cite[Conjecture~6.3]{MSY}.
The key divisibility holds for every fusion ring. It extends the
assertion about the different in Theorem~\ref{thm:different}
to arbitrary formal codegrees.

\begin{theorem}\label{thm:all-different}
Let \(E\) be an irreducible complex representation of a fusion ring \(R\),
with character field \(K\) and formal codegree \(f\). Then
\(\mathfrak D_{K/\QQ}\mid f\mathcal O_K\).
\end{theorem}

Equivalently, \(f\mathcal O_K\subseteq\mathfrak D_{K/\QQ}\).
Neither categorifiability nor cyclotomicity is required.
For commutative fusion rings the conductor ideal formula in
\cite[Proposition~6.1]{LI} also gives this divisibility.
The proof in \mbox{\projectcite{Order}{1}{Theorem~4.2}} uses the character
identity of \cite[Lemma~2.3]{Ost} and trace duality.

\paragraph{The norm conjecture.}
For a complex fusion category the bound concerns the norm in
\(\QQ(f)\), which can be smaller than the character field \(K_E\).
Write \(v_p\) for an extension of the \(p\)-adic valuation to
\(\overline{\QQ}\), normalized by \(v_p(p)=1\).

\pdfbookmark[3]{Conjecture 6.3 of Meng, Schopieray and Yu}{msynorm}
\begin{corollary}\label{cor:norm}
Let \(f=f_E\) be a formal codegree of a complex fusion category \(\C\).
Set \(F=\QQ(f)\), \(d=[F:\QQ]\) and \(N=N_{F/\QQ}(f)\).
For primes \(p\),
\[
            p\mid N\ \Longrightarrow\ v_p(N)\ge d/2,\qquad
            2\mid N\ \Longrightarrow\ v_2(N)\ge d.
\]
If \(0<v_p(f)<1\), then \(K_E\) is tamely ramified there with index \(e>1\)
and \(v_p(f)=1-1/e\).
\end{corollary}

The first inequality settles Conjecture~6.3 without assuming a pivotal
structure. The Fibonacci codegree \(f=(5+\sqrt5)/2\) attains
equality at \(p=5\), since \(d=2\) and \(N=5\).
The proof in \mbox{\projectcite{Order}{2}{Corollary~4.3}} uses
Ostrik's \(d\)-number theorem \cite[Theorem~1.2]{Ost} and, for the
stronger bound at two, the cyclotomicity of character values
\cite[Theorem~8.51]{ENOa}.

\paragraph{When the Grothendieck ring is a maximal order.}
Under the following hypothesis, the codegree generates the different
of \(\QQ(f)\) and the Frobenius--Perron dimensions of the simple
objects form an integral basis of that field.

\pdfbookmark[3]{When the Grothendieck ring is a maximal order}{maxorder}
\begin{corollary}\label{cor:order}
In Corollary~\ref{cor:norm}, suppose no integer \(m>1\) divides \(f\)
in \(\mathcal O_F\). Then the Frobenius--Perron character identifies
\(K_0(\C)\) with \(\mathcal O_F\), and \((f)=\mathfrak D_{F/\QQ}\).
If \(N=p^a\) with \(p\) prime and \(a\) a positive integer, then \(p\)
is odd, \(a=d-1\) and \(d\mid(p-1)/2\).
\end{corollary}

The proof in \mbox{\projectcite{Order}{3}{Corollary~4.4}} builds on
Schopieray's theorem \cite[Theorem~4.4]{Sch}.
Conjecture~6.4 of Meng, Schopieray and Yu \cite{MSY} concerns global
dimensions of degree \(d\) and norm \(p^a\) with \(0<a\le d\).
When the global dimension is a formal codegree and \(a<d\), the
corollary gives \(a=d-1\) and \(d\mid(p-1)/2\). It leaves the case
\(a=d\) and the classification open.

\clearpage
\subsection{Recognition from characters}\label{sec:recognition}

A partial character table can sometimes determine all the
fusion rules. Suppose a fusion ring \(R\) has just one nonlinear
irreducible representation, of degree two, so
\[
            R\otimes_{\ZZ}\CC\simeq\CC^\ell\oplus M_2(\CC).
\]
The linear characters on a common ordered fusion basis and basis
duality determine the structure constants up to passage to the
opposite ring. They also determine the formal codegrees
\mbox{\projectcite{Frontier}{339}{Theorem~14.4}},
\projectcite{Frontier}{341}{Corollary~14.8}.

\paragraph{Recovering the category.}
Let \(\operatorname{ch}(G)\) be the based character ring of a
nonabelian finite simple group \(G\). For a complex fusion category
\(\C\) with \mbox{\(K_0(\C)\cong\operatorname{ch}(G)\)} as based rings,
\mbox{\projectcite{Characters}{6}{Proposition~2.1}} gives
\[
 \C\simeq\operatorname{Rep}_{\CC}(G)\ \text{as tensor categories}
 \quad\Longleftrightarrow\quad \C\text{ is WGT}
 \quad\Longleftrightarrow\quad \C\text{ admits a braiding}.
\]
Equivalently, \(\Z(\C)\) has a proper nontrivial fusion subcategory.

Since \(\FPdim(\C)=\sum_{\chi\in\Irr(G)}\chi(1)^2=|G|\),
Theorem~\ref{thm:dimension} gives recognition for
\mbox{\(|G|<352\,800\)}. Without a size restriction,
\projectcite{Characters}{2}{Theorem~1.1} covers all alternating groups
\(A_n\) for \(n\ge5\), all sporadic groups and several families of
Lie type, including \(\mathrm{PSL}_2(q)\) for every prime power \(q\ge4\).

The recognition conjecture \projectcite{Characters}{2}{Conjecture~1.2}
asserts that \(\operatorname{Rep}_{\CC}(G)\) is the unique complex categorification
of \(\operatorname{ch}(G)\) up to tensor equivalence for every such \(G\).
A counterexample would answer both questions of \S\ref{sec:intro}.
It would be integral and non-WGT, and its center
would be a non-pointed simple integral modular category of dimension
\(|G|^2\) \mbox{\projectcite{Characters}{6}{Proposition~2.1}}.

\section{When prime arithmetic forces decomposition}\label{sec:decomposition}

A modular category is \emph{prime} if every braided Deligne
decomposition has a trivial factor. For \emph{tensor-primeness} one
considers all tensor decompositions.

\subsection{A graph determined by the dimension}

For \(D=\prod_\ell\ell^{a_\ell}\), form a graph \(\Gamma(D)\) on its
prime divisors. Join distinct \(s,\ell\) if, in either direction,
\[
 s\mid\ell^{2j}-1
 \quad\text{for some }1\le j\le\lfloor a_\ell/2\rfloor.
\]
By \projectcite{Families}{14}{Theorem~8.3}, every integral WGT modular
category of dimension \(D\) splits over the connected components
\(\Pi\) of \(\Gamma(D)\) as
\[
 \C\simeq\mathop{\boxtimes}_{\Pi}\C_\Pi,\qquad
 \FPdim(\C_\Pi)=\prod_{\ell\in\Pi}\ell^{a_\ell}.
\]
The WGT hypothesis may be omitted if all repeated primes lie in one
component, in particular if \(2\mid D\) or \(3\mid D\).
Disconnection therefore forces a nontrivial factorization.

For connected graphs we consider the existence of prime categories
and the detection of a decomposition in a given category.

\clearpage
\subsection{An exact existence criterion at square-free roots}\label{sec:signed}

Let \(L\) be composite and square-free. Partition its prime divisors
as \(S\sqcup T\), assign a sign \(\epsilon_t\in\{1,-1\}\) to each
target \(t\in T\), and draw an edge \(s\to t\) precisely when
\[
 s\in S,\qquad t\in T,\qquad s\mid t-\epsilon_t.
\]
A prime integral modular category of dimension \(L^2\) exists if
and only if some such graph is connected after forgetting directions.
With all signs \(+1\), this characterizes existence of a tensor-prime
integral fusion category of dimension \(L\). For any integral fusion
category of dimension \(L\), tensor-primeness is equivalent to primeness
of its center \projectcite{Families}{17}{Corollary~8.6}.

The proof of \projectcite{Families}{16}{Theorem~8.5} establishes both
criteria under the WGT hypothesis. The cube-free theorem supplies it
in dimension \(L^2\) with a braiding and in dimension \(L\) without
one \cite[Theorem~1.1 and Corollary~1.2]{Cube}.

\paragraph{Why the signs matter.}
Take \(L=5\cdot7\cdot29\). The graph \(\Gamma(L^2)\) is connected.
But \(5\mid29+1\) and \(7\mid29-1\), so the two possible edges
would require opposite signs at the same target. Every integral
modular category of this dimension therefore decomposes.

\subsection{A criterion from the character table}\label{sec:residue}

Fix an integral modular category with the positive spherical structure.
We can decide whether it splits with two prescribed coprime dimensions
directly from its character table. No WGT hypothesis is required.

Partition the prime divisors of \(D\) into nonempty sets \(J,K\).
Put \(D_J=\prod_{p\in J}p^{v_p(D)}\) and \(D_K=D/D_J\).
For each prime choose a place in a common cyclotomic field of
character values. Let \(\mathcal P_J\) be the partition obtained by
joining labels in the same full \(p\)-block for any \(p\in J\) and
taking connected components. Write \(P_J\) for the class of the unit,
and similarly for \(K\).

For \(B\in\mathcal P_J\) and \(C\in\mathcal P_K\), the submatrix
\(s_{B,C}\) of \(s=S/\sqrt D\) is a partial isometry. All its nonzero
singular values are one and
\[
             \operatorname{rank}s_{B,C}=|B\cap C|
       \qquad\text{\projectcite{Frontier}{132}{Theorem~9.3}} .
\]
This turns the splitting problem into a rank-one test.

\begin{theorem}[Coprime splitting,
{\projectcite{Frontier}{135}{Theorem~9.7}}]\label{thm:splitting}
The following are equivalent.
\begin{enumerate}[label=(\roman*),leftmargin=*,nosep]
\item The submatrix \(s_{P_J,P_K}\) has rank one.
\item \(P_J\cap P_K=\{\one\}\).
\item \(\C\) splits as a braided product \(\C_J\boxtimes\C_K\)
with factor dimensions \(D_J,D_K\).
\end{enumerate}
The factors have label sets \(P_J,P_K\) and are mutual M\"uger
centralizers.
\end{theorem}

\paragraph{Sources and verification.}
The companion manuscripts give the proofs. The
\newproofhref{checks/README.md}{verification guide} links to the
calculations and classification tables. The
\newproofhref{CORRECTIONS.md}{correction notes} identify superseded results.
Independent human verification is pending.

\clearpage
\linespread{1}\selectfont
\section*{References}
\addcontentsline{toc}{section}{References}

% Use the usual bibliography labels and citation anchors in each group.
\newenvironment{referencegroup}[1]{%
  \let\section\subsection
  \renewcommand{\refname}{#1}%
  \begin{thebibliography}{BDP-F}%
  \addcontentsline{toc}{subsection}{#1}%
  \small
  \setlength{\baselineskip}{11.2pt}%
  \setlength{\itemsep}{.7pt}%
  \setlength{\parskip}{0pt}%
  \setlength{\parsep}{0pt}%
}{\end{thebibliography}}
\newcommand{\manuscriptpages}[1]{\unskip\nobreak\hfill\mbox{#1~pages}\newline}

\begin{referencegroup}{Companion manuscripts and supplements}

\bibitem[App]{Order}
\sourcepdf{\sourcefileOrder}{\emph{Norms of formal codegrees and maximal orders}}\manuscriptpages{5}
Repository appendix to \S\ref{sec:codegrees}, 2 January 2027.

\bibitem[Dim]{NewDimension}
\sourcepdf{\sourcefileNewDimension}{\emph{Dimension bounds for weak group-theoreticity}}\manuscriptpages{1\,592}
Research draft, 2 January 2027.
\newproofhref{research-drafts/dimension-324000/START-HERE.md}
{Proof guide and accompanying computations}.

\bibitem[Rank]{NewRank}
\sourcepdf{\sourcefileNewRank}{\emph{A rank bound for simple integral modular categories}}\manuscriptpages{326}
Research draft, 1 January 2027.
\newproofhref{rank-bounds/rank100/README.md}
{Companion and certificate guide}.

\bibitem[Fam]{Families}
\sourcepdf{\sourcefileFamilies}{\emph{Infinite families of dimensions and arithmetic decomposition}}\manuscriptpages{18}
Research draft, 2 January 2027.
\companionhref{research-drafts/dimension-families/README.md}{Proof guide and tables}.

\bibitem[Perf]{Perfect}
\sourcepdf{\sourcefilePerfect}{\emph{Perfect integral modular fusion categories through rank 77}}\manuscriptpages{76}
Research draft, 2 January 2027.
\perfectfile{README.md}{Census and checks}.

\bibitem[Local]{Local}
\sourcepdf{\sourcefileLocal}{\emph{Local restrictions for integral modular categories}}\manuscriptpages{141}
Research supplement, 1 January 2027.
\newproofhref{research-drafts/local-restrictions/README.md}{Examples and checks}.

\bibitem[C36]{Codegree}
\sourcepdf{\sourcefileCodegree}{\emph{Ternary blocks meeting a simple of codegree \(36\)}}\manuscriptpages{13}
Research supplement, 1 January 2027.
\newproofhref{rank-bounds/codegree36/README.md}{Reading guide}.

\bibitem[BDP-D]{Dimension}
\sourcepdf{\sourcefileDimension}{\emph{Weakly integral braided fusion
categories below dimension \(5400^2\)}}\manuscriptpages{29}
S.~Burciu, J.~Dong and S.~Palcoux. Companion to the joint project, 2026.

\bibitem[BDP-F]{Frontier}
\sourcepdf{\sourcefileFrontier}{\emph{Arithmetic restrictions on braided fusion categories of dimension
\(p^6q^6r^4\)}}\manuscriptpages{423}
S.~Burciu, J.~Dong and S.~Palcoux. Research draft, revised November 2026.

\bibitem[BDP-R]{Rank}
\sourcepdf{\sourcefileRank}{\emph{The rank of simple integral modular data}}\manuscriptpages{98}
S.~Burciu, J.~Dong and S.~Palcoux. Complete manuscript, revised 20 November 2026.

\bibitem[BDP-T]{ThreePrime}
\sourcepdf{\sourcefileThreePrime}{\emph{Braided fusion categories with dimension dividing \(p^6q^6r^4\)}}\manuscriptpages{47}
S.~Burciu, J.~Dong and S.~Palcoux. Companion to the joint project, revised November 2026.
\end{referencegroup}

\begin{referencegroup}{Published works and preprints}

\bibitem[Cube]{Cube}
T.~A.~Azzouz, S.~Burciu, J.~Dong and S.~Palcoux,
\href{https://hexagonmath.org/2612.01778v1}{\emph{Weakly integral braided
fusion categories of cube-free dimension}}, Hexagon~2612.01778v1, 17~pages.

\bibitem[BDP]{Core}
S.~Burciu, J.~Dong and S.~Palcoux,
\sourcepdf{Manuscript.pdf}{\emph{Prime factors of fusion-category dimensions:
weak group-theoreticity, rank and decomposition}},
\href{https://hexagonmath.org/2611.00233v3}{Hexagon~2611.00233v3} (2026), 252~pages.

\bibitem[D]{Dong}
J.~Dong,
\href{https://doi.org/10.1007/s11401-026-0019-6}
{\emph{Classification of certain weakly integral fusion categories}},
Chinese Ann. Math. Ser.~B \textbf{47} (2026), 555--572.

\bibitem[EGNO]{EGNO}
P.~Etingof, S.~Gelaki, D.~Nikshych and V.~Ostrik,
\href{https://math.mit.edu/~etingof/egnobookfinal.pdf}{\emph{Tensor Categories}},
Mathematical Surveys and Monographs, vol.~205, AMS, 2015.

\bibitem[ENO]{ENO}
P.~Etingof, D.~Nikshych and V.~Ostrik,
\href{https://doi.org/10.1016/j.aim.2010.06.009}
{\emph{Weakly group-theoretical and solvable fusion categories}},
Adv. Math. \textbf{226} (2011), 176--205.

\bibitem[ENO1]{ENOa}
P.~Etingof, D.~Nikshych and V.~Ostrik,
\href{https://doi.org/10.4007/annals.2005.162.581}{\emph{On fusion categories}},
Ann. of Math. \textbf{162} (2005), 581--642.

\bibitem[KOS]{KOS}
Y.~Kashina, K.~Oseledets and Y.~Sommerh\"auser,
\href{https://hexagonmath.org/2612.11952v1}
{\emph{On the Exponent of a Semisimple Hopf Algebra}},
Hexagon~2612.11952v1, 23~pages.

\bibitem[LPR]{LPR}
Z.~Liu, S.~Palcoux and Y.~Ren,
\href{https://doi.org/10.1142/S0129167X23500301}
{\emph{Interpolated family of non-group-like simple integral fusion rings
of Lie type}}, Internat. J. Math. \textbf{34} (2023), 2350030.

\bibitem[MSY]{MSY}
Y.~Meng, A.~Schopieray and Z.~Yu,
\href{https://arxiv.org/abs/2612.46733v1}{\emph{Fusion categories of prime global dimension}},
preprint, arXiv:2612.46733v1.

\bibitem[N]{Natale}
S.~Natale,
\href{https://doi.org/10.4171/jncg/177}
{\emph{On weakly group-theoretical non-degenerate braided fusion categories}},
J. Noncommut. Geom. \textbf{8} (2014), 1043--1060.

\bibitem[NP]{NP}
S.~Natale and J.~Plavnik,
\href{https://doi.org/10.2140/ant.2012.6.1171}
{\emph{On fusion categories with few irreducible degrees}},
Algebra Number Theory \textbf{6} (2012), 1171--1197.

\bibitem[Ost]{Ost}
V.~Ostrik, \href{https://doi.org/10.4310/MRL.2009.v16.n5.a11}
{\emph{On formal codegrees of fusion categories}},
Math. Res. Lett. \textbf{16} (2009), 895--901.

\bibitem[PC]{Characters}
S.~Palcoux, \sourcepdf{\sourcefileCharacters}{\emph{Categorifications of
the character rings of non-abelian finite simple groups}},
\href{https://hexagonmath.org/2612.04396v1}{Hexagon~2612.04396v1}, 154~pages.

\bibitem[P]{LI}
S.~Palcoux, \href{https://hexagonmath.org/2612.06459v2}
{\emph{Local integrality and Brauer theory for modular categories}},
Hexagon~2612.06459v2, 27 December 2026, 85~pages.

\bibitem[Sch]{Sch}
A.~Schopieray, \href{https://doi.org/10.1016/j.jalgebra.2020.10.014}
{\emph{Norm, trace, and formal codegrees of fusion categories}},
J. Algebra \textbf{568} (2021), 362--385.

\bibitem[Sh]{Shen}
C.~Shen, \href{https://hexagonmath.org/2612.03400v2}
{\emph{Dimension Gaps and Haagerup--Izumi Recognition from Rank-Two Module
Categories}}, Hexagon~2612.03400v2, 20~pages.
\end{referencegroup}
\end{document}